\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{mathrsfs,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Ocal}{\mathcal O}
\newcommand{\HH}{\mathcal H}
\newcommand{\TT}{\mathcal T}
\newcommand{\KK}{\mathcal K}
\newcommand{\F}{\mathbf F}
\newcommand{\pa}{\partial}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\vp}{v_p}
\newcommand{\leg}[1]{\left(\frac{#1}{p}\right)}
\newcommand{\dd}{\mathrm d}
\DeclareMathOperator{\diag}{diag}

\title[Two weighted Ap\'ery supercongruences]{Two weighted Ap\'ery supercongruences at arbitrary lengths}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\address{Independent researcher, Croatia}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medell\'in, Colombia}
\date{December 25, 2026}
\hypersetup{pdftitle={Two weighted Ap\'ery supercongruences at arbitrary lengths},pdfauthor={Vedran Men{\dj}u\v{s}i\'c and Santiago Pineda Montoya}}
\makeatletter
\let\originalsetauthors\@setauthors
\def\@setauthors{\originalsetauthors
  \begin{center}\small\textit{Research Manuscript}\end{center}}
\makeatother
\begin{document}
\begin{abstract}
We prove two prime-power congruences of Zudilin for weighted sums
of Ap\'ery numbers and extend them to arbitrary lengths divisible by the
prime. At primes $p\ge5$ the transfer error at length $pN$ is divisible
by $p^{3+3v_p(N)}$. At $3$ we determine its first nonzero digit for
each of the two sums at every length $3^s m$ with $3\nmid m$.
The sixth sum loses one digit precisely at $s=1$. The proof uses an
analytic dilation of two adjacent Ap\'ery numbers, a three-moment
reduction and a separate polynomial calculation at the ramified prime.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}

Zudilin's equation~(11) in \cite{z} proposes two congruences at prime
power lengths for weighted sums of Ap\'ery numbers. An exception at length
three is recorded there. Our aim is to explain both the exponent in
the modulus and the exception. We work at arbitrary lengths divisible
by the prime, and at 3 we determine the first nonzero digit for every
such length.

Put \(A_{-1}=0\) and
\[
 A_n=\sum_{k=0}^n\binom nk^2\binom{n+k}k^2,\quad
 e^2=6,\quad \rho=5+2e,\quad q=\rho^2=49+20e.
\]
Define two integer sums by
\begin{equation}\label{def}
 S_6(N)+eS_5(N)=\rho\sum_{n=0}^{N-1}(8n+4+e)A_nq^n.
\end{equation}
We index from zero and use the empty sum at length zero. Write
\(q^n=V_n+20eU_n\). Both sequences satisfy
\(T_{n+2}=98T_{n+1}-T_n\), with
\((U_0,U_1)=(0,1)\) and \((V_0,V_1)=(1,49)\).
Thus the two coordinates in the order of \cite[eq.~(11)]{z} are
\begin{align*}
 S_5(N)&=\sum_{n<N} A_n\big((800n+640)U_n+(16n+13)V_n\big),\\
 S_6(N)&=\sum_{n<N} A_n\big((1920n+1560)U_n+(40n+32)V_n\big).
\end{align*}
We use \(\vp(p)=1\) and the Legendre symbol \(\leg{a}\), with value zero
if \(p\mid a\). When \(3\mid N\) write
\(D_6(N)=S_6(N)-3S_6(N/3)\).

\begin{introtheorem}\label{main}
For every prime \(p\ge5\) and every positive integer \(N\),
in \(\Z_p\) one has
\begin{align}
 S_5(pN)&\equiv p\leg{-3}S_5(N)\pmod{p^3N^3},\label{g5}\\
 S_6(pN)&\equiv p\leg{-2}S_6(N)\pmod{p^3N^3}.\label{g6}
\end{align}
Here \(p^3N^3\Z_p=p^{3+3\vp(N)}\Z_p\).
\end{introtheorem}

\begin{introtheorem}\label{ram}
Let \(m\ge1\) with \(3\nmid m\), and let \(s\ge1\). Set \(t_1=2\)
and \(t_s=3s\) for \(s\ge2\). Then
\begin{align}
 S_5(3^s m)&\equiv(-1)^m 3^{3s+1}\pmod{3^{3s+2}},\label{e5}\\
 D_6(3^s m)&\equiv(-1)^{\lfloor m/3\rfloor}3^{t_s}\pmod{3^{t_s+1}}.
 \label{e6}
\end{align}
In particular their valuations are exactly \(3s+1\) and \(t_s\).
\end{introtheorem}

\begin{introcorollary}[Zudilin's two Ap\'ery congruences]\label{cor}
Let \(p\) be an odd prime, \(s\ge1\), \(d_5=-3\) and \(d_6=-2\).
For \(j=5,6\) we have
\[
 S_j(p^s)\equiv p\leg{d_j} S_j(p^{s-1})\pmod{p^{3s}},
\]
except at \((j,p,s)=(6,3,1)\).
\end{introcorollary}
\begin{proof}
Use Theorem~\ref{main} with \(N=p^{s-1}\) and Theorem~\ref{ram}
with \(m=1\), recalling that
\(\big(\frac{-3}{3}\big)=0\) and \(\big(\frac{-2}{3}\big)=1\).
At the exception \(D_6(3)=77919552\equiv9\pmod{27}\).
\end{proof}

\paragraph{Relation to previous results.}
The analytic transformation goes back to Chan and Zudilin
\cite[Thm.~5.1 and (6.5)]{cz}. Guillera's mosaic prescription
\cite[\S2]{gu} already motivates separate quadratic characters at
length \(p\). Indeed, up to rational factors, the two radicals in
\(\sqrt2(S_6-eS_5)=\sqrt2 S_6-2\sqrt3 S_5\) give precisely the two
components. Zudilin \cite{z} specifies the two integer sums, the
prime power modulus and the exception. For the auxiliary Bauer series
we use the telescoping argument of Zudilin \cite[Thm.~1]{vh}.
Beukers \cite[Cor.~1.21 and Thm.~1.22]{be} studies related
supercongruences at length \(p\). For the simpler weight \(2n+1\)
on Ap\'ery numbers, Y.~Zhang \cite{zh} proves a congruence at arbitrary
lengths for \(p\ge5\). We need that weight at \(p=3\).
The assertions here concern the two quadratic weights in \eqref{def}
and their exact errors at the ramified prime.

For comparison, P.~Zhang \cite[Theorem~7]{PZhang} proves a
congruence with multiplier \(p\leg{D}\) and modulus \(p^{3\ell}\)
for Fourier coefficients at indices \(np^\ell\) and \(np^{\ell-1}\)
of a meromorphic modular form. The corresponding hypergeometric
prediction in \cite[Conjectures~5.13--5.14 and Remark~5.15(5), (5.18)]{PZhang}
concerns parameters \((1/2,1/6,5/6)\). Our proof instead reduces
the weighted Ap\'ery sums to three moments and uses Bauer's series
with parameters \((1/2,1/2,1/2)\) at argument \(-1\).
Neither result here assumes the hypergeometric prediction.

\section{Proof strategy and dependencies}

The arithmetic input is Lemma~\ref{dil}. It expresses two consecutive
Ap\'ery numbers at dilated indices as a matrix times the original
pair, with coefficients analytic in the index. A scalar congruence
for \(A_{pn}\) alone would lose information when adding successive
blocks. Proposition~\ref{outer} reduces each sum to three moments and
a boundary at the final index. The boundary contains the cube of
that index. The three moments satisfy a differential system, so that
an identity at a common expansion point determines the transformation
between two reductions. At 3 a direct comparison on a disk replaces
the unramified argument. After the homogeneous terms have been
determined exactly, a finite coefficient calculation suffices for all
lengths simultaneously.

\begin{center}
\begin{tikzpicture}[box/.style={draw,rounded corners=2pt,align=center,
    font=\small,minimum height=8mm,inner sep=3pt},
    result/.style={box,thick,fill=black!5},prior/.style={box,dashed,draw=citeblue},
    edge/.style={-{Stealth[length=1.6mm]},thin}]
 \node[box] (d) at (0,0) {Dilation, Lemma~\ref{dil}};
 \node[box] (o) at (0,-1.25) {Moments, Proposition~\ref{outer}};
 \node[prior] (wz) at (-4.8,-1.25) {Bauer sign \\ \cite{vh}};
 \node[prior] (cz) at (4.8,-1.25) {Change of variable \\ \cite{cz}};
 \node[box] (b) at (-3.5,-2.8) {Bauer row, \eqref{bauerrow}};
 \node[box] (z) at (0,-2.8) {Gauge, \eqref{gauge}};
 \node[box] (r) at (3.7,-2.8) {Reversal, \eqref{odd}};
 \node[box] (t) at (-3.5,-4.1) {Transport, \eqref{transport}};
 \node[box] (f) at (3.7,-4.1) {Disk and digits, Section~\ref{digits}};
 \node[result] (a) at (-3.5,-5.4) {Theorem~\ref{main}};
 \node[result] (c) at (3.7,-5.4) {Theorem~\ref{ram}};
 \foreach \a/\b in {d/o,o/b,wz/b,b/t,z/t,z/f,r/f,t/a,f/c}
     \draw[edge] (\a)--(\b);
 \draw[edge] (o.south east) -- (r.north west);
 \draw[edge] (cz.south west) -- (2.75,-1.93) -- (0,-1.93) -- (z.north);
\end{tikzpicture}
\end{center}
Dashed boxes give external identities, thin outlines denote internal
results and shading marks the main theorems. The gauge identity
enters both arguments. Section~\ref{three} treats the common disk at 3.
\section{Dilation of the two Apéry entries}\label{dilation}
We first verify the classical Apéry recurrence
\begin{equation}\label{rec}
 n^3 A_n=C(n) A_{n-1}-(n-1)^3 A_{n-2},\qquad
 C(n)=(2n-1)(17n(n-1)+5).
\end{equation}
Here is a short check. Set \(a(n,k)=\binom nk^2\binom{n+k}k^2\),
zero outside the summation range. For \(n\ge1\) set
\[
 G(n,k)=4(2n+1)(2k^2-3k-4n(n+1))a(n,k-1).
\]
Cancellation of factorials gives
\[
 (n+1)^3a(n+1,k)-C(n+1)a(n,k)+n^3a(n-1,k)
 =G(n,k+1)-G(n,k)
\]
for \(0\le k\le n+1\), including the two ends by substitution.
Sum over \(k\) and use \(A_0=1,\ A_1=5\).

For a complete coefficient ring \(R\), write \(R\langle t\rangle\)
for series whose coefficients tend to zero in the \(p\)-adic topology.
The valuation of a series is the infimum of the valuations of its
coefficients. Equivalently, reduction modulo each \(p^a\) gives
a polynomial. In particular translations by integral elements and
evaluation at integral points preserve integrality. We will use
the following uniqueness observation. If a restricted series over
a separated, torsion-free \(\Z_p\)-algebra vanishes at every positive
integer, it is zero. Otherwise remove its least power of the
variable, evaluate at \(p^t\), and pass to the limit to obtain that
its first nonzero coefficient vanishes. The argument applies one
variable at a time.

\begin{lemma}\label{dil}
For any odd prime, with \(\lambda=3\) for \(p\ge5\) and
\(\lambda=1\) for \(p=3\), there is a matrix
\[
 M(n)\in I+p^\lambda n^3 M_2(\Z_p\langle n\rangle),\qquad
 M(-n)=J_0M(n)J_0,\qquad J_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
such that for every integer \(n\ge1\)
\begin{equation}\label{MM}
 \binom{A_{pn}}{A_{pn-1}}=M(n)\binom{A_n}{A_{n-1}} .
\end{equation}
\end{lemma}

\begin{proof}
\textit{Two moments.}
Let \(w_n(k)=\prod_{1\le j<k}(1-n^2/j^2)^2\) and put
\(B_n=(A_n+A_{n-1})/2,\ D_n=(A_n-A_{n-1})/2\).
At index \(k\ge1\) the two binomial summands equal
\(w_n(k)n^2(n\pm k)^2/k^4\), respectively.
Since \(w_n(1)=1,\ w_n(n+1)=0\), summing
\(w_n(k)-w_n(k+1)\) gives
\begin{equation}\label{mom}
 B_n=3n^2\sum_{k=1}^n\frac{w_n(k)}{k^2},\qquad
 D_n=2n^3\sum_{k=1}^n\frac{w_n(k)}{k^3}.
\end{equation}

\textit{Removing multiples of \(p\).}
For integers \(k\ge0\), put
\[
 g(n,k)=\prod_{\substack{1\le l<pk\\p\nmid l}}(1-p^2n^2/l^2)^2,\quad
 P_b(n,k)=\prod_{1\le a<b}\left(1-\frac{p^2 n^2}{(p(k-1)+a)^2}\right)^2.
\]
In each block \(p(k-1)+1,\ldots,pk\) the factors with index divisible
by \(p\) contribute \(w_n(k)\). Thus for \(i=2,3\)
\begin{align}
 p^i\sum_{l=1}^{pn}\frac{w_{pn}(l)}{l^i}
 &=\sum_{k=1}^nw_n(k)\bigl(k^{-i}+f_i(n,k)\bigr),\label{blockinner}\\
 f_i(n,k)&=\frac{g(n,k)-1}{k^i}
   +p^i g(n,k-1)\sum_{b=1}^{p-1}
       \frac{P_b(n,k)}{(p(k-1)+b)^i}.\label{finner}
\end{align}

\textit{Bounds needed for division.}
Write \(H_r=\sum_{b=1}^{p-1}b^{-r}\), and let \(S_l(k)\) be the
polynomial \(\sum_{j=0}^{k-1}j^l\). Its coefficients have valuation
at least \(-\lfloor\log_p(l+1)\rfloor\), by expansion in falling
factorials and summation of each such factorial.
Indeed \(j^l\) is an integral combination of falling factorials
\(j^{\underline r}=j(j-1)\cdots(j-r+1)\) for \(0\le r\le l\),
whose sums are \(k^{\underline{r+1}}/(r+1)\). Grouping the unit
indices as \(pj+b\) in the logarithm and expanding the denominator
in powers of \(pj/b\) gives a restricted extension in \(n,k\).
\begin{equation}\label{log}
 \log g=-2\sum_{m\ge1,\ l\ge0}
   \frac{p^{2m+l}n^{2m}}{m}\binom{-2m}{l}H_{2m+l}S_l(k).
\end{equation}
All series below converge coefficientwise and in the restricted series
norm. For \(d\ge1\) the valuations of the coefficients of \(k^d\)
in both \(\log g\) and \(g-1\) are at least
\[
 \begin{cases}
 \max(3,\,2+d/2)&p\ge5,\\
 1+2d/3&p=3 .
 \end{cases}
\]
Indeed \(l\ge d-1\), \(2m-\vp(m)\ge2\), and the bound before
exponentiation is \(2+l-\lfloor\log_p(l+1)\rfloor\), improved by
one for \(l=0,m=1,p\ge5\) since \(H_2\equiv0\bmod p\).
For \(p\ge5,\ l\ge1\) use
\(\lfloor\log_p(l+1)\rfloor\le(l-1)/2\).
For \(p=3\) use \(\lfloor\log_3(l+1)\rfloor\le(l+1)/3\).
In the exponential the loss in the \(r\)-th power is at most
\((r-1)/(p-1)\). Also \(g-1\) is even in \(n\) and divisible by \(n^2 k\).

For \(j\ge0\), writing \(f_{ij}=[k^j]f_i\), we obtain
\begin{equation}\label{fb}
 \vp(f_{ij})\ \ge\
 \begin{cases}
 3+\max(0,(j-1)/2)&p\ge5,\\
 2+2j/3&p=3 .
 \end{cases}
\end{equation}
To see this for the second term of \eqref{finner}, before multiplication
by \(g(n,k-1)\) use the bound \(i+j\) from the unit denominators.
For \(i=2,j=0,p\ge5\) the sum modulo \(p\) after removing \(p^2\)
is \(H_2\). Translation \(k\mapsto k-1\) preserves the increasing
lower bounds for positive degrees. The only possible term of degree
\(-2\) is \([k]g\) for \(i=3\), divisible by \(n^2\), with valuation
at least 3 for \(p\ge5\) and 2 for \(p=3\). There is no initial term
of degree \(-3\).

\textit{Reduction to principal parts.} For \(P(1)=0\), put
\[
 \TT P=(1-n^2/k^2)^2P(k+1)-P(k).
\]
The polynomial part of \(\TT(k^d-1)\) has leading term \(d k^{d-1}\)
for \(d\ge1\). Reducing a single \(k^j\) in descending degree therefore
costs at most \(\vp((j+1)!)\) in valuation, including all coefficients
of the quotient and the negative powers. Since
\(\vp((j+1)!)\le j/(p-1)\), \eqref{fb} lets us add all reductions.
The resulting reduced coefficients have valuation at least 3 if
\(p\ge5\), at least 2 if \(p=3\). For \(p\ge5,j=1\) the factorial
is a unit. More explicitly, for \(p\ge5,j\ge2\) the excess over
3 is at least \((j-1)/2-j/4\ge0\). For \(p=3\) the excess over 2
is at least \(j/6\). Both tend to infinity. Each reduction path
visits a degree at most once, which explains why a single factorial
bounds the cumulative loss. Thus
\begin{equation}\label{innerred}
 f_i=\TT P_i+a_i/k+b_i/k^2+c_i/k^3,\qquad P_i(1)=0 .
\end{equation}
All coefficients are restricted and even in \(n\).
Since \(P_i(k+1)\) has a factor \(k\), the order \(-4\) disappears.
In fact \(b_2,c_2,c_3\) have a factor \(n^4\) and \(b_3\) has a
factor \(n^2\), with the same valuation bounds after division by
these powers. This follows by inspecting \(\TT\) and the initial
order \(-2\) term.

\textit{The simple pole vanishes.}
Fix an integer \(n\ge1\), and define
\[
 R_n(k)=\prod_{l=0}^{n-1}\left(\frac{k+l}{k-l-1}\right)^2,\qquad
 R_n(k+1)=(1-n^2/k^2)^2R_n(k).
\]
For a Laurent series \(U\) as in \eqref{innerred} use the functional
\(\mathcal R_n(U)=[k^{-1}]R_n(k)U(k)\), expanding \(R_n\) at infinity.
This is continuous because the coefficients of that expansion are
integral. It kills \(\TT P\), since for polynomials the result is
the coefficient of \(k^{-1}\) in a translated rational function
minus the original one. Pass to the limit for restricted \(P\).
Also \(\mathcal R_n(k^{-1})=1\) and
\(\mathcal R_n(k^{-2})=\mathcal R_n(k^{-3})=0\).

After cancellation of the factors with indices divisible by \(p\),
\[
 g(n,k)=\frac{R_{pn}(pk)}{R_n(k)}
       =\prod_{\substack{1\le l<pn\\p\nmid l}}
            \left(\frac{pk+l}{pk-l}\right)^2 .
\]
Indeed the quotient is regular on \(|k|_p<p\), has value 1 at 0,
and its successive quotient is the product over the \(p-1\) unit
indices in the next block. This proves equality first at nonnegative
integers and then as restricted series. Using the shift formula for
\(R_{pn}\) gives on \(1<|k|_p<p\)
\begin{equation}\label{residue}
 R_n(k)(k^{-i}+f_i(n,k))=
 p^i\sum_{b=1}^{p}
  \frac{R_{pn}(p(k-1)+b)}{(p(k-1)+b)^i}.
\end{equation}
Here \(g\) for fixed integral \(n\) is represented by the rational
quotient just obtained. Consequently the Laurent series
\(k^{-i}+f_i(n,k)\) is, for fixed integral \(n\), the expansion of a rational
function of \(k\) regular on \(0<|k|_p<p\). The formal pairing
\(\mathcal R_n\) therefore equals the coefficient of \(k^{-1}\) on the
annulus \(1<|k|_p<p\). The bounds in \eqref{fb} already give convergence for
\(0<|k|_p<p^{1/2}\) when \(p\ge5\), and for
\(0<|k|_3<3^{2/3}\) when \(p=3\). Rationality extends the
calculation to the whole annulus \(1<|k|_p<p\).
The annulus can be taken in a complete algebraic closure of \(\Q_p\). Each pole \(x=l\) of \(R_{pn}(x)/x^i\)
is an integer. In the summand with \(b\equiv l\bmod p\) it gives a
pole at \(k=1+(l-b)/p\) inside the closed unit disk, and in the
others it gives poles of absolute value \(p\). By partial fractions
the coefficient of \(k^{-1}\) on this annulus is therefore \(p^{i-1}\)
times the sum of all finite residues of \(R_{pn}(x)/x^i\).
That sum is zero because the function is \(O(x^{-2})\) at infinity.
Thus \(a_i=0\) for each fixed integer \(n\), hence identically.

Finally \(\sum_{k=1}^n w_n(k)\TT P_i(k)=0\) by telescoping. In the
coordinates \((B_n,D_n)\) the dilation in \eqref{mom} is exactly
\[
 \begin{pmatrix}
 1+b_2 & 3c_2/(2n)\\
 2nb_3/3&1+c_3
 \end{pmatrix}.
\]
The off-diagonal entries are odd, the diagonal entries even. The
division by 3 accounts for the weaker bound at \(p=3\). Conjugating
back proves the lemma.
\end{proof}

\begin{lemma}[Independence of adjacent entries]\label{indep}
Let the coefficients belong to a complete, separated, torsion-free
\(\Z_p\)-algebra.
If \(u(n)A_n+v(n)A_{n-1}=0\) for all positive integers \(n\), with
\(u,v\) restricted, then \(u=v=0\).
\end{lemma}
\begin{proof}
Otherwise divide out the common
lowest power of \(n\) and take limits at \(n=p^t\) and \(2p^t\).
Both state vectors converge by \eqref{MM}, since consecutive
differences at stage \(t\) lie in \(p^{\lambda+3t}\Z_p^2\). For \(p\ge5\) their
determinant is \(5^2-73=-48\bmod p\). At \(p=3\) the determinant at
\(n=3,6\) is \(6\bmod9\) by \eqref{rec}, and stays so by \eqref{MM}.
In either case the limits are independent over \(\Q_p\), a contradiction.
For the stated coefficient algebras one inverts \(p\) in the last
linear system. The algebra embeds in its localization by torsion-freeness.
\end{proof}

\section{An exact three-moment reduction}\label{blocks}
We need two sequences. For type A take \(a_n=A_n\). For type B take
\(a_n=\binom{2n}n^3\) and \(p\ge5\).
For either type write
\[
 \F_N(z)=\sum_{m=0}^{N-1}a_m z^m(1,m,m^2)\tr,\qquad
 L=D\theta^3+c_2\theta^2+c_1\theta+c_0,\quad\theta=z\,\dd/\dd z .
\]
The following table records the coefficients.
\[
\begin{array}{c|cccc}
 &D&c_2&c_1&c_0\\ \hline
 {\rm A}&1-34z+z^2&3z(z-17)&3z(z-9)&z(z-5)\\
 {\rm B}&1-64z&-96z&-48z&-8z .
\end{array}
\]
In type B, \(L=\theta^3-64z(\theta+1/2)^3\).
Let \(C_L\) be the companion matrix with ones on the superdiagonal
and last row \(-(c_0,c_1,c_2)/D\). The truncated equation is
\begin{equation}\label{boundary}
 \theta\F_N=C_L(z)\F_N+
 \frac{N^3 z^N}{D(z)}\begin{pmatrix}0\\0\\ \eta_N(z)\end{pmatrix},\qquad
 \eta_N=\begin{cases}zA_{N-1}-A_N&{\rm A},\\-a_N&{\rm B}.\end{cases}
\end{equation}
This follows by retaining the last one or two coefficients in \(L\)
applied to the first component.

\paragraph{Coefficient rings.}
Let the long and short arguments be \(z,x\). We use the following
settings, always with \(D(z),D(x)\) units.
\begin{itemize}
\item Near \(y=0\), work over the \(p\)-adic completion of
\(\Ocal[y,1/P(y)]\), where \(\Ocal\) is the ring of integers of a
finite extension of \(\Q_p\), \(P(0)\) is a unit, and \(z/y,x/y^p\)
are units. We assume \(t=z^p/x\in1+pR\) and \(t(0)=1\),
where \(R\) denotes the completed ring. All factors inverted below
are units also at the point of evaluation. Expansion embeds \(R\)
in \(\Ocal[[y]]\), as is seen by reducing modulo each \(p^j\) and
clearing denominators.
\item At \(p=3\) in type A we also use \(z=1+e u,\ x=1\),
\(R=\Z_3[e]\langle u\rangle\). Then \(t=z^3\in1+3R\).
\end{itemize}
In the first setting \(t\) at zero is the quotient of the units
\((z/y)^p\) and \(x/y^p\). In the second, \(e^2=6\) gives
\((1+eu)^3-1\in3R\) and \(D_{\rm A}(1)=-32\) is a unit.
In both settings \(t^n=\exp(n\log t)\) is a restricted series in \(n\).
In the first setting the logarithmic derivatives below are taken
with \(\pa=y\,\dd/\dd y\), in the second with \(\pa=\dd/\dd u\).

\begin{proposition}\label{outer}
There is a matrix \(\HH(z,x)\) over \(R\), independent of \(N\),
and restricted columns \(U,V\in R\langle N\rangle^3\), such that
\begin{equation}\label{exact}
 \F_{pN}(z)=\HH(z,x)\F_N(x)+
 N^3x^N\bigl(a_N U(N)+a_{N-1}V(N)\bigr).
\end{equation}
In type B, \(V=0\). For \(p\ge5\) both columns are divisible by \(p^3\).
Furthermore
\begin{equation}\label{horizontal}
 \pa\HH=(\pa\log z)C_L(z)\HH-\HH(\pa\log x)C_L(x).
\end{equation}
In the first setting \(\HH|_{y=0}=\diag(1,p,p^2)\).
\end{proposition}

\begin{proof}
\textit{One block.} Apply a test polynomial \(P(m)\) from \(1,m,m^2\).
In type A, advancing \eqref{rec} by \(0\le j<p\) steps gives
\[
 A_{pn+j}=\alpha_j(pn) A_{pn}+(pn)^3\beta_j(pn) A_{pn-1}.
\]
Here \(\alpha_0=1,\ \beta_0=0\). The only denominators are products of
\((pn+i)^3\), \(1\le i<p\), so the power series in \(pn\) are integral.
By Lemma~\ref{dil} the block after removing \(x^n\) becomes
\begin{equation}\label{blockrow}
 t^n\sum_{j=0}^{p-1}z^j P(pn+j)A_{pn+j}
       =L_0(n)A_n+n^3 V_0(n)A_{n-1}.
\end{equation}
The formula holds at \(n=0\) as well, since \(M(0)=I\), the
second coordinate has factor \(n^3\), and \(A_0=1\).
Both coefficients are restricted. If \(p\ge5\), \(V_0\) and every
coefficient of \(L_0\) in degrees \(\ge3\) are divisible by \(p^3\).
Indeed the \(j\)-th coefficient of \(t^n\) has valuation at least
\(j-\vp(j!)\), and the coefficients from powers of \(pn\) have
valuation at least their degree. For \(j\ge3\) we have
\(j-\vp(j!)\ge3\) when \(p\ge5\), directly for \(j=3\)
and by \(\vp(j!)\le(j-1)/4\) thereafter.

In type B one uses
\[
 a_{pn+j}=a_{pn}64^j\left(\frac{(pn+1/2)_j}{(pn+1)_j}\right)^3,
 \qquad
 \Lambda(n)=a_{pn}/a_n\in1+p^3 n^3\Z_p\langle n\rangle ,
\]
where \((v)_j=v(v+1)\cdots(v+j-1)\).
For the last assertion set
\[
 T(n)=\sum_{j=0}^{n-1}\sum_{b=1}^{p-1}\log(1+pj/b)
 =\sum_{m\ge1}\frac{(-1)^{m-1}p^m H_m}{m} S_m(n).
\]
Removing the multiples of \(p\) from the factorials gives
\(\log\Lambda=3(T(2n)-2T(n))\), with unit parts normalized by
\((p-1)!\) in each block. This logarithm can be exponentiated since
each normalized block is \(1\bmod p\). The terms of \(T\) lie in
\(p^3\Z_p\langle n\rangle\). Use \(H_2\equiv0\bmod p\),
\(2H_1\equiv-pH_2\bmod p^2\) by pairing, and
\(m-\vp(m)-\lfloor\log_p(m+1)\rfloor\ge3\) for \(m\ge3,p\ge5\).
Their valuations tend to infinity. The product
\(\prod_{b=1}^{p-1}(1+pj/b)\) is unchanged by \(j\mapsto-1-j\)
by reversing the factors. Backward summation gives \(T(-n)=-T(n)\).
Thus \(T(2n)-2T(n)\) starts in degree at least 3.
This proves the assertion and \eqref{blockrow} for type B with
\(A\) replaced by \(a\) and \(V_0=0\).

\textit{Division and the upper boundary.} Shift the second summand of
\eqref{blockrow} by one. The new scalar weight is
\[
 W(n)=L_0(n)+x(n+1)^3 V_0(n+1)
\]
and the term to subtract at the end is \(x^NN^3 a_{N-1}V_0(N)\).
For a restricted series \(f\), put
\[
 \KK_x f(n)=
 \begin{cases}
 xC(n+1)f(n+1)-x^2(n+1)^3 f(n+2)-n^3f(n)&{\rm A},\\
 64x(n+1/2)^3f(n+1)-n^3 f(n)&{\rm B}.
 \end{cases}
\]
Its value on \(n^d\) has degree \(d+3\) and leading coefficient
\(-D(x)\), a unit. Consequently every restricted \(W\) has a unique
decomposition
\begin{equation}\label{division}
 W(n)=h_0+h_1 n+h_2 n^2+\KK_x f(n).
\end{equation}
Polynomial division is bounded in the coefficient norm, hence extends
by continuity, with uniqueness by reduction to polynomials modulo
each \(p^j\). In type A direct telescoping gives
\begin{equation}\label{tel}
 \sum_{n<N} x^n A_n\KK_x f(n)=
 N^3x^N\bigl(A_N f(N)-x A_{N-1} f(N+1)\bigr).
\end{equation}
In type B only \(a_N f(N)\) occurs in parentheses. This proves
\eqref{exact} with row \((h_0,h_1,h_2)\).
In type A the corresponding entries in \((U,V)\) are
\((f(N),-xf(N+1)-V_0(N))\). Indeed \eqref{rec} at \(n+1\)
writes the summand of \eqref{tel} as the forward difference
of its right side at \(N=n\), whose value at zero is zero.
The quotient \(f\) is
divisible by \(p^3\) for \(p\ge5\) because the degrees \(\ge3\)
of \(W\) are. At the cusp only \(j=0\) survives and
\(\KK_0 f=-n^3f\). The dilation matrices are the identity modulo
\(n^3\), giving the asserted diagonal.

\textit{Why the differential equation follows.}
Suppose a row polynomial \(P\) of degree at most two satisfies
\[
 \sum_{n<N}x^n a_nP(n)=N^3x^N(a_N u(N)+a_{N-1}v(N))
\]
for all \(N\), with restricted \(u,v\) and \(v=0\) in type B.
In type A subtract the identities at \(N=n+1,n\), divide by \(x^n\)
and use \eqref{rec}. Cancellation is valid even at the cusp since
\(x\) is then \(y^p\) times a unit in a subring of \(\Ocal[[y]]\).
The coefficient of \(A_{n-1}\) on the right
is \(-n^3(xu(n+1)+v(n))\). Independence forces \(v(n)=-xu(n+1)\),
and then \(P=\KK_x u\). In type B cancellation of \(a_n\ne0\)
gives the same conclusion directly. Uniqueness in \eqref{division}
forces \(P=0\). Now differentiate \eqref{exact} and use
\eqref{boundary} at both lengths. The long boundary has
\(z^{pN}=x^N t^N\), and in type A \eqref{MM} supplies its two
entries. Derivatives of the boundary coefficients remain restricted
because the derivations preserve the coefficient rings continuously.
Differentiating \(x^N\) adds a factor \(N\pa\log x\).
All resulting boundaries therefore have the displayed form.
Thus the remaining row polynomial is zero, giving \eqref{horizontal}.
\end{proof}

\paragraph{Uniqueness at the cusp and a quadratic form.}
In the first setting the constant terms of the two connections in
\eqref{horizontal} are \(J,pJ\), where \(J\) has ones on the
superdiagonal and otherwise zeros. The equation for coefficient \(j>0\)
is invertible over the fraction field because
\(X\mapsto JX-pXJ\) is nilpotent. In fact left and right
multiplication commute, and every term in their fifth power
contains at least three copies of one of the two multiplications. Thus the initial matrix fixes the
formal solution. Define the symmetric matrix \(G(z)\) by
\[
 Y\tr GY=2D Y_0Y_2-DY_1^2+(\theta D)Y_0Y_1+
                 (c_1-\tfrac12\theta^2D)Y_0^2 .
\]
Substitution yields \(\theta G+C_L\tr G+G C_L=0\).
For example \(c_2=3\theta D/2\) and
\(\theta(c_1-\theta^2D/2)=2c_0\).
The matrices on both sides of
\begin{equation}\label{form}
 \HH(z,x)\tr G(z)\HH(z,x)=p^2 G(x)
\end{equation}
satisfy the same equation for the short argument and agree at zero.
Indeed, writing \(K=\HH\tr G(z)\HH\), the long terms
cancel and \(\pa K=-(\pa\log x)(C_L(x)\tr K+K C_L(x))\).
The constant coefficient operator is again a sum of two commuting
nilpotents. The same argument gives equality in \(R\).
At a point \(z=x\), a nonzero left eigenrow \(\ell=(a,b,0)\)
with \(b\ne0\) therefore has eigenvalue \(\pm p\), since
\(\ell G^{-1}\ell\tr=-b^2/D\ne0\), and one can invert \eqref{form}
over the fraction field.

\section{Bauer's row at the fixed point}\label{bauer}
Take \(p\ge5\) and \(u=-1/64\). To realize \(z=x=u\) in type B
put \(z=y,\ x=y^p(1+c y)\) at \(y=u\), with
\(c=(u^{1-p}-1)/u\in p\Z_p\). Thus \(t(0)=1\).
The reduction \eqref{division} commutes with specialization by
continuity, so its value depends only on the arguments and \(t\).
We prove
\begin{equation}\label{bauerrow}
 (1,4,0)\HH_{\rm B}(-1/64,-1/64)=p\leg{-1}(1,4,0).
\end{equation}

Write \(h=(p-1)/2,\ I n=-1/2-n,\ b_m=a_m(-1/64)^m\).
The ratio \(b_{m+1}/b_m=\tau(m)=-((m+1/2)/(m+1))^3\) satisfies
\(\tau(I m-1)=1/\tau(m)\).
For \(0\le j<p\) let \(r_j(n)=b_{pn+j}/b_n\), continued by the
restricted formulas above. Extend the index using
\[
 r_{j+1}(n)=\tau(pn+j)r_j(n),\qquad
 r_{j+p}(n)=\tau(n)r_j(n+1).
\]
These identities hold meromorphically by the integer formulas.
For \(1\le d\le h\), \(r_{p-d}(n)=(n+1/2)^3 u_d(n)\)
with restricted \(u_d\), since the rising factorial contains the
factor \(p(n+1/2)\). Thus \(r_{-d}(n)=-n^3u_d(n-1)\) is restricted.

Since \(p I n+h-j=I(pn+j)\), the quotient
\(r_{h-j}(I n)/r_j(n)\) is independent of \(j\) by the first
ratio identity. Denote it by \(c(n)=r_h(I n)/r_0(n)\), which is
restricted as \(r_0\) is a unit. Using the second identity at
\(j=p\) and \(\tau(I n-1)\tau(n)=1\) gives \(c(n+1)=c(n)\).
Explicitly,
\[
 \frac{r_{h-p}(I n)}{r_p(n)}
 =\frac{r_h(I n-1)}{\tau(I n-1)\tau(n)r_0(n+1)}
 =c(n+1).
\]
This identity only needs the meromorphic extension at \(h-p\).
The preceding shift relations follow by clearing their denominators
and using uniqueness of restricted series at nonnegative integers.
Hence \(c\) is constant by density. Taking \(j=h\) in the definition gives
\(c(n)=r_0(I n)/r_h(n)\), so \(c(I n)c(n)=1\) and \(c^2=1\).
To fix the sign, note \(r_h(I n)=r_0(I n)\prod_{i<h}\tau(p\,I n+i)\).
At \(n=0\) we have \(r_0(0)=1\) and
\(r_0(-1/2)=\Lambda(-1/2)\,(u^{p-1})^{-1/2}\equiv1\bmod p\), since
\(\Lambda\in1+p^3n^3\Z_p\langle n\rangle\) and the binomial branch about \(1\)
is used for \(u^{(p-1)n}\). Each factor
\(\tau(i-p/2)=-\bigl((2i+1-p)/(2i+2-p)\bigr)^3\) is a \(p\)-adic unit, and
\[
 c(0)\equiv(-1)^h\Bigl(\frac{\prod_{k=1}^h 2k}{\prod_{k=1}^h(2k-1)}\Bigr)^3
 =(-1)^h\Bigl(\frac{2^{p-1}h!^2}{(p-1)!}\Bigr)^3\equiv(-1)^h\bigl((-1)^h\bigr)^3=1
 \pmod p
\]
by Wilson's theorem, \(h!^2\equiv(-1)^{h+1}\) and \(2^{p-1}\equiv1\).
Equivalently \(c(0)\equiv(-1)^h((1/2)_h/h!)^3\) with
\((1/2)_h/h!=\binom{p-1}{h}4^{-h}\equiv(-1)^h\). As \(c^2=1\) and
\(p\) is odd, \(c=1\).

For \(P(m)=4m+1\), let \(W(n)=\sum_{j=0}^{p-1}P(pn+j)r_j(n)\).
Replacing the index range by \(-h,\ldots,h\) leaves its remainder
in \eqref{division} unchanged. In fact the difference for \(p-d\)
and \(-d\) is
\[
 (n+1/2)^3g_d(n)+n^3g_d(n-1),\qquad
 g_d(n)=P(pn+p-d)u_d(n),
\]
which equals \(-\KK_x[g_d(\,\cdot\,-1)](n)\), as \(64x=-1\).
The new sum equals \(-W(I n)\) by reflection. Also
\((\KK_x f)(I n)=-\KK_x[f(1/2-\,\cdot\,)](n)\).
Consequently the remainder has degree at most two and is odd under
\(I\). It is a multiple of \(4n+1\). By \eqref{form} the multiple
is \(\pm p\). At \(N=1\), \eqref{exact} identifies it modulo \(p^3\)
with \(\sum_{j=0}^{p-1}(4j+1)b_j\).
We only need this sum modulo \(p^2\). We include the relevant
part of Zudilin's proof of Van Hamme's congruence (B.2)
\cite[Thm.~1]{vh}. Put
\[
 F(n,k)=\frac{(-1)^{n+k}(4n+1)(1/2)_n^2(1/2)_{n+k}}
 {n!^2(n-k)!(1/2)_k^2},\qquad
 G(n,k)=\frac{2(-1)^{n+k}(1/2)_n^2(1/2)_{n+k-1}}
 {(n-1)!^2(n-k)!(1/2)_k^2},
\]
using zero for a reciprocal negative factorial, with \(G\) used
only for \(k\ge1\). Cancellation gives
\(F(n,k-1)-F(n,k)=G(n+1,k)-G(n,k)\).
For \(1\le k\le h\), \(G(h+1,k)\) is divisible by \(p^3\)
because \((1/2)_{h+1}^2\) supplies two factors of \(p\),
\((1/2)_{h+k}\) supplies another and the denominator is a unit.
Summing over \(0\le n\le h\) and then over \(k\), and discarding
\(j>h\) whose \(b_j\) are divisible by \(p^3\), leaves
\[
 F(h,h)=(2p-1)(1/2)_{p-1}/h!^2\equiv(-1)^h p\pmod{p^2}.
\]
Indeed the factor \(p/2\) occurs once, the remaining product is
\(2\bmod p\) by Wilson's theorem, and \(h!^2\equiv(-1)^{h+1}\bmod p\).

Since \((-1)^h=\leg{-1}\) and the two candidates \(p,-p\) are
distinct modulo \(p^2\), this proves \eqref{bauerrow}.

\section{Transport to the two conjugate Apéry points}\label{change}
Use the change of variables of Chan and Zudilin
\cite[Thm.~5.1 and (6.5)]{cz} given by
\begin{equation}\label{map}
 a=1+y,\quad b=1-8y,\quad z=yb/a,\quad w=-ya^3/b^3,
 \qquad h=a b^{-3/2}.
\end{equation}
At the cusp use the square root with constant term 1.
Here and below the letter \(h\) in the transformation denotes its
prefactor. Define
\[
 \delta=\frac{z}{z'}\frac{\dd}{\dd y},\qquad
 c=\frac{\delta h}{h},\qquad d=\frac{\delta w}{w},\qquad
 J=h\begin{pmatrix}
 1&0&0\\ c&d&0\\ \delta c+c^2&\delta d+2cd&d^2
 \end{pmatrix}.
\]
This maps three derivative values of a type B solution to those
of a type A solution. For an explicit verification set \(J_*=J/h\). Then
substitution of \eqref{map} gives the rational identity
\begin{equation}\label{gauge}
 \delta J_*+cJ_*+dJ_* C_{\rm B}(w)=C_{\rm A}(z)J_* .
\end{equation}
The first two rows follow by the product rule. For the last row
one can substitute \(c=(z/z')(1/a+12/b)\) and
\(d=(z/z')(1/y+3/a+24/b)\), then clear denominators.
For clarity, if \(T\) is the third row of \(J_*\), the three
numerators to simplify are the entries of
\[
 D_{\rm A}(z)\big(\delta T+cT+dT C_{\rm B}(w)\big)
     +(c_{0,\rm A},c_{1,\rm A},c_{2,\rm A})(z)J_* .
\]
A short way to check them is to use
\(z'=(1-16y-8y^2)/a^2\) and to replace
\(D_{\rm B}(w)\) by \((b^3+64ya^3)/b^3\) before expansion.
All three numerators are zero.

Take \(p\ge5\) and work in each unramified component containing \(e\),
with Frobenius \(\sigma(e)=\leg{6}e\). Put
\[
 y_0=(-22+9e)/4,\qquad
 Y=y^p(1+\xi y),\qquad
 \xi=\bigl(\sigma(y_0)/y_0^p-1\bigr)/y_0\in p\Ocal.
\]
Indeed \(y_0\bar y_0=-1/8\), and \(Y(y_0)=\sigma(y_0)\).
Use \((z(y),z(Y))\) in type A and \((w(y),w(Y))\) in type B.
In the first setting of Proposition~\ref{outer}, invert all
denominators, both leading coefficients \(D\), and the units needed
for \(J_*\) and its inverse. They are units at the cusp and at
\(y_0\), as checked below. Both quotients \(z(y)^p/z(Y)\)
and \(w(y)^p/w(Y)\) are \(1\bmod p\) with
constant term 1. We claim
\begin{equation}\label{transport}
 \HH_{\rm A}(z(y),z(Y))=
 J(y)\HH_{\rm B}(w(y),w(Y))J(Y)^{-1}.
\end{equation}
In the product the two radicals occur only through
\[
 \frac{h(y)}{h(Y)}
 =\frac{a(y)}{a(Y)} b(y)^{3(p-1)/2}
          \left(\frac{b(Y)}{b(y)^p}\right)^{3/2}.
\]
The last power is a convergent binomial series about 1 in \(R\).
Thus the product is defined throughout the indicated ring.
By \eqref{gauge} it is horizontal for type A, and \(J(0)=I\).
Uniqueness at the cusp and injectivity of expansion prove
\eqref{transport} before specialization.

Direct calculation at \(y_0\) gives
\[
 \begin{gathered}
 z=\rho^{-2},\qquad w=-1/64,\qquad a=9(e-2)/4,\qquad b=9/\rho,\\
 yz'/z=8/9,\qquad yw'/w=4/3,\qquad 8c=e-1,\qquad 8d=12,\\
 D_{\rm A}(z)=64z,\qquad D_{\rm B}(w)=2 .
 \end{gathered}
\]
In particular the promised unit conditions hold also at the conjugate.
Write \(L_e=\rho^{-1}(4-e,8,0)\), \(\ell=(1,4,0)\). Formally
\(L_e J(y_0)=3\rho^{-1}h(y_0)\ell\). Only the ratio of this scalar
to the corresponding short scalar is needed. It has square 1 since
\[
 (3\rho^{-1})^2 a(y_0)^2/b(y_0)^3=1/8.
\]
Here the comparison is in the unramified coefficient ring,
using the displayed ratio of prefactors. It requires no
square root at either isolated point. To fix its sign put \(u_0=3\rho^{-1}a(y_0)\), \(b_0=b(y_0)\).
The above binomial prescription gives its reduction
\[
 \frac{u_0}{\sigma(u_0)}b_0^{3(p-1)/2}
 \equiv (b_0^3/u_0^2)^{(p-1)/2}=8^{(p-1)/2}\equiv\leg{2}\pmod p.
\]
Therefore \eqref{bauerrow} and \eqref{transport} give
\[
 L_e\HH_{\rm A}(\rho^{-2},\sigma(\rho^{-2}))=p\leg{-2}\sigma(L_e).
\]
Using \eqref{exact}, \(L_e\F_N(\rho^{-2})=S_6(N)-eS_5(N)\), and the boundary
term carries \(p^3N^3\) by Proposition~\ref{outer}.
If \(\leg6=-1\), then \(\sigma\) is the conjugation \(e\mapsto-e\),
\(\sigma(\rho^{-2})=\rho^2\) and \(\sigma(L_e)\F_N(\rho^{2})=S_6(N)+eS_5(N)\). Hence
\[
 S_6(pN)-eS_5(pN)\equiv p\leg{-2}\bigl(S_6(N)+eS_5(N)\bigr)\pmod{p^3N^3}.
\]
The basis \(1,e\) is integral and free in the inert case.
The coordinate at \(1\) gives \eqref{g6}, and that at \(e\) gives
\(S_5(pN)\equiv-p\leg{-2}S_5(N)=p\leg{-3}S_5(N)\).
If \(\leg6=1\), then \(e\in\Z_p\), \(\sigma\) is the identity and the same
equality holds with \(\sigma(L_e)=L_e\). Together with the equality for the
other square root \(-e\) it gives both congruences after division by the unit
\(2e\). In both cases \(\leg{-2}\leg{6}=\leg{-3}\).

This completes the proof of Theorem~\ref{main}.

\section{The exceptional prime 3}\label{three}
In this section \(\mathscr E\) denotes the set of sequences
\[
 N^3\bigl(A_N u(N)+A_{N-1}v(N)\bigr),\qquad
 u,v\in\Z_3\langle N\rangle .
\]
It is closed under addition, integral scalar multiplication and
\(N\mapsto3N\) by Lemma~\ref{dil}. Put
\(B(N)=\sum_{n<N}(2n+1)A_n\). We will prove the three inclusions
\begin{equation}\label{threeincl}
 S_5(3N)\in\mathscr E,\qquad
 S_6(3N)-c_*B(N)\in\mathscr E,\qquad
 B(3N)-3B(N)\in\mathscr E
\end{equation}
for a constant \(c_*\in\Z_3\). All statements are about the whole
sequence as \(N\) varies.

\subsection{The homogeneous term cancels for the fifth sum}
In the second setting of Proposition~\ref{outer} each column of
\(\HH_{\rm A}(z,1)\) satisfies the homogeneous type A equation
in three derivative coordinates by \eqref{horizontal}. The two
endpoints \(q,q^{-1}\) belong to \(z=1+eu,\ |u|_3\le1\).
To compare them write
\[
 \begin{gathered}
 t=(X-2)/4,\quad B_0=5-2X,\quad y=9t-1,\quad H=t(1-2X/5)^{-3/2},\\
 z=(9t-1)B_0/t,\qquad v=64w=-64(9t-1)t^3/B_0^3 .
 \end{gathered}
\]
Here \(H\) is the prefactor in \eqref{map} up to a constant.
Choose the binomial branch at \(X=0\). On \(|X|_3\le3^{-1/2}\)
the identities
\[
 z-1=\frac{-2(9X^2-44X+54)}{X-2},\qquad
 v+1=\frac{(X^2-6)(9X^2-44X+54)}{4(2X-5)^3}
\]
give \(v_3(z-1)\ge1/2,\ v_3(v+1)\ge3/2\) in the disk norm.
Moreover \(z'(0)=-17\), and
\[
 v'/3=(X-2)^2(3X^2-18X+26)/(2(2X-5)^4)
\]
is a unit there.

For clarity, each first component of a homogeneous column on this
disk can be written \(H(X)g(v(X))\) with \(g\) solving
\(\vartheta^3g=v(\vartheta+1/2)^3g\), \(\vartheta=v\,\dd/\dd v\).
Indeed the type B companion in the variable \(v\) has integral
ordinary differential coefficients about \(v=-1\), since \(v\)
and \(1-v\) are units. Its three fundamental columns initialized
by the identity there have Taylor coefficients of valuation at
least \(-v_3(j!)\) in degree \(j\) by successive differentiation.
They converge for \(v_3(v+1)>1/2\). Their determinant at \(v(0)\)
is a unit. Pulling them back by \eqref{gauge} gives three independent
solutions at \(X=0\) since \(z'(0)v'(0)H(0)\ne0\).
Uniqueness of formal solutions there gives equality on the entire
disk by convergence. In particular both endpoints use the same \(g\).

At \(X=s=\pm e\), direct substitution gives
\[
 z(s)=(5-2s)^2,\quad v(s)=-1,\quad
 8\frac{zH'}{z'H}(s)=-1+s,\quad 8\frac{zv'}{z'}(s)=-12 .
\]
Also \(\rho H(-e)=\rho^{-1}H(e)\). In fact
\(t(-e)/t(e)=-\rho\) and \(B_0(-e)/B_0(e)=\rho^2\), whose square
root congruent to 1 in the residue field is \(-\rho\).
For a homogeneous solution the two functionals from \eqref{def}
and its conjugate therefore both equal
\[
 3\rho H(-e)\{g(-1)-4g'(-1)\}.
\]
Apply \eqref{exact} with \(x=1\) at the two arguments. The main
terms agree on every column. The boundary coefficients at \(q^{-1}\) are the Galois conjugates of
those at \(q\). Indeed the decomposition \eqref{division} depends only on
\(z\), with \(x=1\) and \(t=z^3\). The automorphism \(e\mapsto-e\) of
\(\Z_3[e]\) carries the construction for \(z=1+eu\) to the one for
\(z=1-eu\), which agrees with it after \(u\mapsto-u\).
In particular \(q^{-1}\) is the conjugate of \(q\). The difference of conjugate boundary
coefficients divided by \(2e\) is therefore the \(e\)-coordinate, which is
integral and restricted over \(\Z_3\).
This proves the first inclusion in \eqref{threeincl}.

\subsection{The odd direction for the sixth sum}
The weights for \(B\) and \(S_6\), respectively, are
\[
 P(m)=2m+1,\qquad
 P(m)=\tfrac12\{\rho^{2m+1}(8m+4+e)+
                    \rho^{-2m-1}(8m+4-e)\}.
\]
Each satisfies \(P(-1-m)=-P(m)\). In the second case the two terms
interchange with a change of sign. In both cases \(P(3n+j)\) is
restricted in \(n\), since \(q^3\in1+3\Z_3[e]\).
Take the block decomposition from \eqref{blockrow} with short argument
1, taking the half-sum of the two evaluations in the second case.
This gives
\begin{equation}\label{odd}
 \sum_{j=0}^2 P(3n+j) A_{3n+j}=L(n)A_n+n^3V(n)A_{n-1}.
\end{equation}
The coefficients lie in \(\Z_3\langle n\rangle\).

We justify reversal of this block at the level of formal states.
Let \(X_0,Y_0\) be independent values at \(n,n-1\), and set
\(X_1=(C(n+1)X_0-n^3Y_0)/(n+1)^3\).
Start the long state at \(3n,3n-1\) by applying \(M(n)\) to
\((X_0,Y_0)\), and advance by \eqref{rec} to \(3n+3,3n+2\).
This gives exactly \(M(n+1)(X_1,X_0)\). Indeed the identity holds
on actual Apéry states for every positive integer \(n\). Clearing
the factors \(3^3(n+1)^3\) and using Lemma~\ref{indep} proves the matrix identity. This is an identity of
meromorphic functions of \(n\).

The recurrence is preserved by reversing the index \(m\mapsto-1-m\)
because \(C(-m)=-C(m+1)\). At the reversed short index \(-1-n\)
the input is \((X_0,X_1)\). By \(M(-t)=J_0M(t)J_0\) the long
input is the preceding terminal pair in reverse order.
For clarity use separate symbols for the short and long solutions.
Write $v_{3n-1},v_{3n}$ for the long initial values, in the order
specified by $(v_{3n},v_{3n-1})^{\mathsf T}=M(n)(X_0,Y_0)^{\mathsf T}$.
Let $I n=-1-n$. The reversed input $(X_0,X_1)$ yields
\[
 M(I n)(X_0,X_1)^{\mathsf T}
 =J_0M(n+1)(X_1,X_0)^{\mathsf T}
 =(v_{3n+2},v_{3n+3})^{\mathsf T}.
\]
The two forward steps after reversal yield $v_{3n+1}$ and $v_{3n}$,
by the recurrence with indices reflected about $-1/2$.
All divisions are performed in the meromorphic function field.
This argument needs no identification between the short sequence
and the long sequence at formal indices. Since $3I n+j=-1-(3n+2-j)$,
the odd weight gives the identity
\[
 L(I n)X_0-(n+1)^3V(I n)X_1=-L(n)X_0-n^3V(n)Y_0.
\]
Comparison gives \(V(I n)=-V(n)\) and
\(L(I n)+L(n)=-C(n+1)V(n)\).
For \(W(n)=L(n)+(n+1)^3V(n+1)\) this says
\[
 W(I n)+W(n)=-\KK_1[V(\,\cdot\,-1)](n).
\]
Since \((\KK_1 f)(I n)=-\KK_1[f(1-\,\cdot\,)](n)\), the unique
remainder in \eqref{division} is odd under \(I\). It is therefore
a multiple of \(2n+1\). This proves the second inclusion and
\(B(3N)-\gamma B(N)\in\mathscr E\) for some \(\gamma\in\Z_3\).

For \(B\) we may use the first setting \(z=y,\ x=y^3\) at \(y=1\)
since \(D_{\rm A}(1)=-32\). Thus \((1,2,0)\) is a left eigenrow
of \(\HH_{\rm A}(1,1)\) with eigenvalue \(\gamma\).
By \eqref{form}, \(\gamma=\pm3\).
Directly from \eqref{rec},
\(B(9)\equiv9\bmod81,\ B(27)\equiv27\bmod243\).
Equivalently the sign follows from the remainder \(3(1+2n)\)
in the independent polynomial computation of Lemma~\ref{finite}.
The error for \(N=9\) is divisible by \(9^3\), forcing
\(\gamma=3\). This proves \eqref{threeincl}.

\section{First digits of the ramified errors}\label{digits}
Write \(X_N=(A_N,A_{N-1})^{\mathsf T}\).
The exact reductions already proved give restricted integral rows
\(R_B,R_5,R_6\) with
\begin{align}
 B(3N)&=3B(N)+N^3R_B(N)X_N,\label{rb}\\
 S_5(3N)&=N^3R_5(N)X_N,\label{r5}\\
 S_6(3N)&=c_*B(N)+N^3R_6(N)X_N.\label{r6}
\end{align}
These are the rows constructed by \eqref{division} and \eqref{tel}.
The next computation takes place in \(\Z_3\langle n\rangle\).
All its congruences are coefficientwise. This allows multiplication
by \(N^3\) after evaluating a row at an arbitrarily divisible \(N\).

\begin{lemma}\label{finite}
Modulo \(729\), put
\[
 u=468n+162n^3+243(n^5+n^7),\qquad
 v=666n+567n^3+486(n^5+n^7).
\]
Then \(c_*\equiv132\) and
\begin{align*}
 R_B(n)&\equiv u(1,1)+243 n^4(1,2),\\
 R_5(n)&\equiv108(1,1),\\
 R_6(n)&\equiv v(1,1)+243(1+n^4)(2,1).
\end{align*}
\end{lemma}

\begin{proof}
We give truncation bounds, division rules and intermediate values
so that all the arithmetic can be repeated with rational polynomials.

\smallskip\noindent\emph{Step 1. The dilation matrix.}
In \eqref{log} take \(p=3\), \(1\le m\le5\) and \(0\le l\le10\).
Use
\[
 S_l(k)=\frac{k^{l+1}-\sum_{r<l}\binom{l+1}{r}S_r(k)}{l+1},
 \qquad H_j=1+2^{-j}.
\]
For \(m\ge6\) one has \(2m-v_3(m)\ge11\), and for \(l\ge11\)
one has \(2+l-\lfloor\log_3(l+1)\rfloor\ge11\).
Thus this polynomial \(L\) represents \(\log g\) modulo \(3^{11}\).
Use \(g=\sum_{r=0}^6 L^r/r!\) to the same precision, since
\(v_3(L)\ge2\) and \(2r-v_3(r!)\ge11\) for \(r\ge7\).
Changing \(L\) by a multiple of \(3^{11}\) preserves this precision
in each term, as \(2(r-1)\ge v_3(r!)\) for \(r\ge1\).
For every unit denominator in \eqref{finner} and \(P_b\) use
\[
 (3(k-1)+b)^{-i}\equiv
 \sum_{l=0}^{10}(-3)^l\binom{i+l-1}{l}b^{-i-l}(k-1)^l
 \pmod{3^{11}}.
\]

Construct \(f_i\) by \eqref{finner}, keeping degrees \(-3\) through
\(12\) in \(k\). For \(j\ge13\), \eqref{fb} and the division estimate
in Lemma~\ref{dil} give
\[
 \left\lceil 2+2j/3\right\rceil-v_3((j+1)!)\ge6.
\]
For \(13\le j\le23\) the left sides in order are
\(6,6,6,7,6,6,7,7,7,8,8\), and for \(j\ge24\) use
\(2+j/6\). Hence higher degrees do not contribute modulo \(3^6\).
For \(d=13,12,\ldots,1\) perform the replacement
\begin{align*}
 f&\longleftarrow f-\frac{[k^{d-1}]f}{d}\,T_d,\\
 T_d&=\sum_{l=0}^{d-1}\binom dl k^l+
       \sum_{l=1}^d\binom dl(-2n^2 k^{l-2}+n^4k^{l-4}).
\end{align*}
Here \(T_d=\TT(k^d-1)\). Use rational coefficients until the end.
At most \(v_3(13!)=5\) digits are lost. Reading the coefficients of
\(k^{-2}\) and \(k^{-3}\) gives, modulo \(729\),
\begin{align*}
 b_2&=81n^6+486n^8,&
 c_2&=90n^4+81n^6+243n^{10},\\
 b_3&=180n^2+324n^4+486n^6+486n^8,&
 c_3&=81n^6+243n^8.
\end{align*}
The coefficient of \(k^{-1}\) vanishes in both computations.
The matrix in the proof of Lemma~\ref{dil} loses at most one more
digit. In the original coordinates we obtain, modulo \(243\),
\begin{align*}
 M_{11}&=1+6n^3+108n^5+81n^6+162n^7+162n^9,\\
 M_{12}&=114n^3+108n^5+162n^7+162n^9,\\
 M_{22}(n)&=M_{11}(-n),\qquad M_{21}(n)=M_{12}(-n).
\end{align*}

\smallskip\noindent\emph{Step 2. Reduction of the three weights.}
Use the following rows on \((A_{3n},(3n)^3A_{3n-1})^{\mathsf T}\),
obtained from \eqref{rec}.
\[
 T_0'=(1,0),\quad
 T_1'=\frac{(C(3n+1),-1)}{(3n+1)^3},\quad
 T_2'=\frac{C(3n+2)T_1'-(3n+1)^3T_0'}{(3n+2)^3}.
\]
Let \(w_B(i)=2i+1\) and
\(w_6(i)+e w_5(i)=\rho(8i+4+e)q^i\). For each weight \(w\) set
\begin{equation}\label{raw}
 (l,r)=\sum_{j=0}^2w(3n+j)T_j',\qquad
 (L_0,n^3 V_0)=(l,27n^3r)M(n).
\end{equation}
Use \((3n+b)^{-3}=\sum_{j=0}^5\binom{j+2}2(-3n)^j b^{-3-j}\)
modulo \(729\), and use
\[
 (q^3)^n\equiv\sum_{j=0}^3\binom n j(q^3-1)^j\pmod{729}.
\]
Indeed \(q^3-1=99q(q-1)\) lies in \(9\Z_3[e]\), and
\(2j-v_3(j!)\ge6\) for \(j\ge4\).
In each case \(l\equiv0\pmod3\). Its nonconstant coefficients are
multiples of 3 by the expansions, and its constant terms are
\(381,648,483\) modulo \(729\), respectively. Thus the precision of
\(M\) in Step 1 suffices for \eqref{raw} modulo \(729\).
The factor \(n^3\) in the second coordinate is exact, so removing
it costs no digits.

Form \(W=L_0+(n+1)^3 V_0(n+1)\). For additional checks, the following
table lists \([n^d]W\) for \(0\le d\le10\) modulo \(729\).
All higher coefficients vanish to this precision.
\[
\begin{array}{c|rrrrrrrrrrr}
 d&0&1&2&3&4&5&6&7&8&9&10\\\hline
 B&435&285&216&261&639&0&567&486&486&486&486\\
 5&432&405&81&540&0&0&0&0&0&0&0\\
 6&672&633&27&306&657&0&162&243&243&243&243
\end{array}
\]
Starting with \(f=0\), for \(d=10,9,\ldots,3\) use
\[
 g=\frac{[n^d]W}{32}n^{d-3},\qquad
 f\longleftarrow f+g,\qquad W\longleftarrow W-\KK_1g .
\]
The divisor is \(-D_{\rm A}(1)=32\). The resulting remainders
are \(3(1+2n),0,132(1+2n)\) modulo \(729\), respectively.
The rows \((f(n),-f(n+1)-V_0(n))\) are exactly the stated residues.
For example, for the fifth sum \(V_0=513\) and \(f=540/32=108\)
modulo \(729\), giving the two equal entries.
\end{proof}

\begin{lemma}\label{defects}
For every integer \(N\ge1\),
\begin{align}
 \frac{S_5(3N)}{N^3}&\equiv108(A_N+A_{N-1})\pmod{729},\label{small5}\\
 \frac{D_6(9N)}{N^3}&\equiv729(A_N-A_{N-1})\pmod{2187}.\label{small6}
\end{align}
\end{lemma}
\begin{proof}
The first assertion follows from \eqref{r5}. Substituting \eqref{rb}
into \eqref{r6} at length \(3N\) and subtracting three times
\eqref{r6} at length \(N\) gives
\[
 \frac{D_6(9N)}{N^3}
 =\big(27R_6(3N)M(N)-3R_6(N)+c_*R_B(N)\big)X_N .
\]
Modulo \(2187\) the first row term is \(1458N(1,1)\).
In fact \(R_6(3N)\) is a multiple of \(27\) and \(M\equiv I\pmod3\).
For the last product one can use \(132R_B\), since \(3\mid c_*\)
and \(9\mid R_B\). Inserting Lemma~\ref{finite}, the coefficients of
\(N,N^3,N^5,N^7\) vanish in the sum. The terms of degree four give
\(-729(2,1)+132\cdot243(1,2)\equiv(0,0)\).
The remaining constant is \(-729(2,1)\equiv729(1,-1)\),
as required.
\end{proof}

\begin{lemma}\label{digitsA}
For \(N\ge0\) one has \(A_N\equiv(-1)^N\pmod3\).
If \(N=3^r m\), \(r\ge0\), \(3\nmid m\), \(m\ge1\), then
\[
 \frac{A_N+A_{N-1}}3\equiv 2(-1)^{\lfloor m/3\rfloor}\pmod3.
\]
\end{lemma}
\begin{proof}
By \eqref{MM}, \(A_{3a}\equiv A_a\pmod3\), also for \(a=0\).
Using \eqref{rec} at \(3a+1,3a+2\) gives
\[
 A_{3a+1}\equiv5 A_{3a},\qquad A_{3a+2}\equiv A_{3a}\pmod9,
\]
since the values of \(C\) are \(5,0\) and the cubes are \(1,-1\)
modulo 9. This proves the parity formula by induction.
By the first row in the \((B_n,D_n)\) coordinates of
Lemma~\ref{dil}, \(A_{3a}+A_{3a-1}\equiv A_a+A_{a-1}\pmod9\)
for \(a\ge1\). Here \(b_2,c_2/n\) are multiples of 9.
We may therefore remove the factor \(3^r\).
Writing \(m=3a+j\) with \(j=1,2\), both adjacent sums are
\(6A_{3a}\) modulo 9. Division by 3 gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ram}]
Take \(N=3^{s-1}m\) in \eqref{small5}.
Dividing by \(3^{3s+1}\), Lemma~\ref{digitsA} gives the residue
\(4m^3\cdot2(-1)^{\lfloor m/3\rfloor}\equiv(-1)^m\pmod3\).
For \(s\ge2\), take \(N=3^{s-2}m\) in \eqref{small6}.
After division by \(3^{3s}\) the residue is
\(2m^3(-1)^m\equiv(-1)^{\lfloor m/3\rfloor}\pmod3\).
Both sign identities follow by distinguishing \(m=3a+1,3a+2\).

It remains to treat \(D_6(3m)\). Since
\(R_6(m)\equiv18m(1,1)\pmod{27}\) and \(3\mid A_m+A_{m-1}\),
\eqref{r6} gives
\[
 D_6(3m)\equiv3\big(44B(m)-S_6(m)\big)\pmod{27}.
\]
Write \(m=3a+j\) as above. By \eqref{rb}, \eqref{r6} and
Lemma~\ref{finite}, \(44B(3a)-S_6(3a)\equiv0\pmod9\), also for
\(a=0\). Since \(q^3\equiv1\pmod9\), the weights of \(S_6\) at
\(3a,3a+1\) are \(3a+5,3a+6\) modulo 9.
Subtracting them from \(44(6a+1),44(6a+3)\), respectively,
leaves \(3,0\) modulo 9. The prefix and possible second term
therefore disappear and
\(D_6(3m)\equiv9A_{3a}\equiv9(-1)^a\pmod{27}\).
\end{proof}

\section{Examples, verification and scope}
At lengths \(3,6,9,12\), the least nonnegative residues of
\(S_5\) in \eqref{e5} are \(162,81,4374,81\).
For \(D_6\) in \eqref{e6} they are \(9,9,729,18\).
In particular the unit part of the length matters.
For \(p=5\) the two differences in \eqref{g5} and \eqref{g6},
divided by \(p^3N^3\), have residues \(2,3\) modulo 5 both at
\(N=1\) and at \(N=5\). Thus a uniform extra digit in
Theorem~\ref{main} is impossible.

\section{Code and reproducibility}
The companion software for both papers is entitled
\emph{Verification code for Fibonacci, Lucas and weighted Ap\'ery
supercongruences (S1, S2, S5 and S6)}.
\par\noindent Zenodo, \href{https://doi.org/10.5281/zenodo.25681031}{doi:10.5281/zenodo.25681031}.

The calculation in Lemma~\ref{finite}
is implemented in \texttt{ramified\_certificate.py}.
The independent program \texttt{ramified\_direct.py} computes the
integer sequences by their recurrences, compares the Ap\'ery numbers
with the binomial definition through index 243, and verifies both
digits at every positive multiple of 3 through 6561.
Both programs run with Python~3.9 or later and its standard library.
The finite precision bounds in Lemma~\ref{finite} are what allow the
argument to reach all lengths. The direct numerical checks serve as
tests of the signs and normalizations.

The two congruences at prime powers follow from the arbitrary-length
statements. The ramified calculation also determines exactly when
one digit is lost in the sixth sum. For \(p\ge5\) the possible
extra divisibility of individual normalized errors remains a
separate question.

\section*{Provenance statement}
This research manuscript builds on the first author's working
draft on weighted Ap\'ery sums.
OpenAI's ChatGPT and Codex agents assisted with the mathematical review,
development of the arguments, preparation of the English text,
literature searches, programming and computational checks. The
accompanying records distinguish exact calculations from numerical
tests. These checks do not constitute a formal verification of the proofs.

\end{document}